\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Tr}{\operatorname{Tr}}
\title[A weighted collision identity]{A weighted collision identity and Helleseth's three-valued conjecture}
\author{Mingchang Liu}
\thanks{Corresponding author: Mingchang Liu, Georgia Institute of Technology,
225 North Ave NW, Atlanta, GA 30332, USA.
Email: \texttt{mliu416@gatech.edu}.
ORCID: \href{https://orcid.org/0009-0005-3830-8742}{0009-0005-3830-8742}.}
\hypersetup{pdftitle={A weighted collision identity and Helleseth's three-valued conjecture},
 pdfauthor={Mingchang Liu}}
\date{}
\begin{document}
\begin{abstract}
We prove Helleseth's three-valued conjecture: over a finite field whose degree over its prime field is a power of two, the Weil spectrum of a power permutation, indexed by nonzero parameters, is never exactly three-valued. This completes the remaining cases in characteristic at least five. The key step is an elementary obstruction in odd characteristic: for every positive odd integer \(d\), the nonempty fibers of \(x^d+(1-x)^d\) cannot all have the same nonzero cardinality residue modulo the characteristic. A fractional-linear substitution identifies multiplicative collision counts with fiber cardinalities, while reflection determines the sum of the elements in each fiber. Evaluating the same weighted collision sum in two ways gives a contradiction. Combining this obstruction with valuation and fiber-count results of Katz and Katz--Langevin shows that both nonzero values of any three-valued power-permutation spectrum have \(p\)-adic valuations strictly greater than half the extension degree, where \(p\) is the characteristic. A further corollary removes the symmetry assumption from an existing quadratic-subfield obstruction. The proofs do not depend on computational enumeration.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}
Let \(F=\F_q\), where \(q=p^n\), and let
\[
 \psi(x)=\exp\!\left(\frac{2\pi i}{p}\Tr_{F/\F_p}(x)\right)
\]
be its canonical additive character. For a positive exponent \(d\) satisfying
\(\gcd(d,q-1)=1\), put
\begin{equation}\label{eq:weil}
 W_d(a)=\sum_{x\in F}\psi(x^d-ax),\qquad a\in F.
\end{equation}
The map \(x\mapsto x^d\) permutes \(F\). Its \emph{Weil spectrum} is
\[
 \mathcal W_d(F)=\{W_d(a):a\in F^\times\}.
\]
Throughout, three-valued means that this set has exactly three elements.
The parameter \(a=0\) is excluded: although \(W_d(0)=0\), including that
parameter would change the question.

These sums describe the crosscorrelation of a maximal linear recursive
sequence and a decimation of it: the crosscorrelation values are precisely
\(W_d(a)-1\), for \(a\in F^\times\); see \cite[Section~3]{KatzSurvey}.
Helleseth \cite[Conjecture~5.2]{Helleseth76} conjectured that three values
cannot occur when \(n\) is a power of two. We prove this in every characteristic.

\begin{theorem}\label{thm:helleseth}
Let \(p\) be a prime, \(n=2^k\) with \(k\geq0\), and \(F=\F_{p^n}\).
For every positive integer \(d\) coprime to \(p^n-1\), the set
\(\mathcal W_d(F)\) does not have exactly three elements.
\end{theorem}

The binary case was settled through the work of Feng \cite{Feng} and
Katz \cite{Katz12}; Katz \cite{KatzDiv} subsequently settled characteristic
three. Prime fields and their quadratic extensions were already covered
in every characteristic, as were symmetric three-valued spectra in
power-of-two degree and Niho exponents; see
\cite[Corollaries~10.9 and~10.15, Theorem~10.14]{KatzSurvey}.
The remaining general range was therefore \(p\geq5\) and \(n=2^k\) with
\(k\geq2\), as recorded in Section~3 (Open Problem~1) of T.~Helleseth and C.~Li's
preprint \emph{An updated review on crosscorrelation of m-sequences}
(\href{https://arxiv.org/abs/2407.16072v1}{arXiv:2407.16072v1}, 2024).

The main issue is to exclude a particular pattern of fiber cardinalities. Write
\begin{equation}\label{eq:fibers}
 P(x)=x^d+(1-x)^d,\qquad N_b=\#\{x\in F:P(x)=b\}.
\end{equation}
Equivalently, \(N_b\) counts pairs \((x,y)\) with
\(x+y=1\) and \(x^d+y^d=b\); these are the differential multiplicities
of \cite[Section~5]{KL}. Katz's valuation dichotomy says that a
three-valued spectrum has integer values \(0,A,B\), and either both
nonzero values have \(p\)-adic valuation greater than \(n/2\), or both
have valuation exactly \(n/2\). His upper bound excludes the first
possibility when \(n\) is a power of two. In the second possibility,
put \(\Delta=-AB/q\). Katz's reduction \cite[Remark~4.6]{KatzDiv} gives
\(p\nmid\Delta\), \(N_b\in\{0,\Delta\}\) for \(b\neq1\), and
\(N_1=A+B+\Delta\). Since \(p\mid A,B\), we obtain
\(N_1\equiv\Delta\pmod p\): all nonempty fibers have the same
nonzero residue.

Earlier arguments used a congruence for the single fiber \(N_1\)
obtained from an orbit count of McGuire \cite{McGuire}; this excludes the second
possibility for \(p=2,3\) \cite[Proposition~3.1 and Lemma~4.2]{KatzDiv}.
Katz and Langevin proposed another route through the existence of a
fiber of size two \cite[Conjecture~6.8 and Remark~6.10]{KL}.
Our argument instead uses all fibers simultaneously and excludes the
common nonzero residue directly.

The obstruction comes from counting multiplicative collisions
\(P(rx)=P(x)\) with weight \(r\). A fractional-linear substitution turns
each collision count, for \(r\neq0,1\), into the size of a nonempty fiber.
On the other hand, reflection \(x\mapsto1-x\) determines the sum of
the elements of every fiber. Under the common-residue hypothesis, these
two descriptions give respectively \(-c\) and \(0\) for the same
field-valued sum, where \(c\neq0\) is the common residue.
Section~\ref{sec:collision} gives this elementary argument.
Section~\ref{sec:application} states the precise published inputs and
combines them with the obstruction.

\begin{samepage}
The same proof yields a conclusion without restricting \(n\) to a power
of two. For a nonzero integer \(m\), let \(v_p(m)\) denote the exponent of
\(p\) in \(m\), and put \(v_p(0)=+\infty\).

\begin{theorem}\label{thm:strict}
Let \(F=\F_{p^n}\), where \(n\geq1\), and let \(d\) be a positive integer
coprime to \(p^n-1\). If \(\mathcal W_d(F)\) has exactly three elements,
then they are integers \(0,A,B\), with \(A,B\neq0\), and
\[
 v_p(A)>\frac n2,\qquad v_p(B)>\frac n2.
\]
\end{theorem}
\end{samepage}

Integrality and the occurrence of zero are due to Katz \cite{Katz12}.
The strict bound was already known for \(p=2,3\)
\cite[Theorem~1.5]{KatzDiv}; for odd \(n\), it follows from the same
dichotomy because integer valuations cannot equal \(n/2\).
The additional content of Theorem~\ref{thm:strict} is therefore
\(p\geq5\) and even \(n\), including degrees that are not powers of two.

\section{A common-residue obstruction}\label{sec:collision}
We first work independently of Weil sums. Cardinalities below are
integers. If \(m\in\Z\), write \(\overline m=m\cdot1_F\) for its image
in \(F\); thus \(\overline{N_b}=c\) expresses a congruence modulo \(p\).

\begin{lemma}\label{lem:obstruction}
Let \(F\) be a finite field of odd characteristic \(p\), with
\(|F|=q>3\), and let \(d\) be any positive odd integer. Set
\(P(x)=x^d+(1-x)^d\) and \(N_b=\#P^{-1}(b)\).
There is no \(c\in\F_p^\times\) such that
\[
 \overline{N_b}=c\qquad\text{for every }b\in F\text{ with }N_b>0.
\]
\end{lemma}

The exponent need not define a permutation. The relevant structure is
the combination of oddness and the identity \(P(1-x)=P(x)\).
The rational expression \((r^d-1)/(r-1)^d\) used below also occurs in
the reparameterization of power-function derivatives in Section~3.2,
Lemmas~3.3--3.4, of D.~J.~Katz, K.~R.~O'Connor, K.~Pacheco and
Y.~Sapozhnikov's preprint \emph{Almost perfect nonlinear power functions
with exponents expressed as fractions}
(\href{https://arxiv.org/abs/2307.15657v3}{arXiv:2307.15657v3}, 2026),
following Hertel and Pott \cite{HP}.
Here the new step is to identify multiplicative collision counts with
these fiber sizes and combine them in a weighted sum.

\begin{proof}
For \(r\in F^\times\), let
\[
 K(r)=\#\{x\in F:P(rx)=P(x)\}.
\]
Fix \(r\neq1\). For \(x\neq0\), put
\begin{equation}\label{eq:substitution}
 t=\frac{1-rx}{(1-r)x}
   =t_0+\frac1{(1-r)x},\qquad t_0=\frac r{r-1}.
\end{equation}
This map is a bijection from \(F^\times\) onto \(F\setminus\{t_0\}\).
Since \(1-t=(x-1)/((1-r)x)\) and \(d\) is odd,
\begin{align}
 ((1-r)x)^dP(t)
  &=(1-rx)^d-(1-x)^d \notag\\
  &=P(rx)-P(x)+(1-r^d)x^d. \label{eq:collision-algebra}
\end{align}
Consequently,
\[
 P(rx)=P(x)
 \quad\Longleftrightarrow\quad
 P(t)=\frac{1-r^d}{(1-r)^d}=:b(r)
 \qquad(x\neq0).
\]
No division by \(1-r^d\) occurs, so this includes \(r^d=1\).
The omitted point satisfies
\[
 P(t_0)=\frac{r^d-1}{(r-1)^d}=b(r).
\]
Thus the transformed fiber is nonempty and the nonzero solutions of the
collision equation number \(N_{b(r)}-1\). The point \(x=0\) is always a
solution, giving the exact integer identity
\begin{equation}\label{eq:count-identity}
 K(r)=1+(N_{b(r)}-1)=N_{b(r)}\qquad(r\in F^\times\setminus\{1\}).
\end{equation}

Suppose that the common residue \(c\neq0\) exists, and consider
\[
 S=\sum_{r\in F^\times}r\,\overline{K(r)}\quad\text{in }F.
\]
For \(r\neq1\), \eqref{eq:count-identity} gives
\(\overline{K(r)}=c\). For \(r=1\), all \(q\) elements solve the
collision equation, so \(\overline{K(1)}=\overline q=0\).
The sum of the nonzero elements of \(F\) is zero; hence
\begin{equation}\label{eq:first-count}
 S=c\sum_{r\in F^\times\setminus\{1\}}r=-c.
\end{equation}

We now recount the same sum by fixing \(x\). The terms with \(x=0\)
contribute \(\sum_{r\in F^\times}r=0\). For each \(x\neq0\), the change
\(z=rx\) gives
\begin{equation}\label{eq:second-count}
 S=\sum_{x\in F^\times}\frac1x
       \sum_{\substack{z\in F^\times\\P(z)=P(x)}}z.
\end{equation}
For each fiber \(T_b=P^{-1}(b)\), reflection permutes its elements, so
\[
 \sum_{z\in T_b}z
 =\sum_{z\in T_b}(1-z)
 =\overline{N_b}-\sum_{z\in T_b}z.
\]
As the characteristic is odd,
\begin{equation}\label{eq:fiber-sum}
 \sum_{z\in T_b}z=\frac{\overline{N_b}}2.
\end{equation}
This also holds if the fiber contains the fixed point \(1/2\).
Removing a possible element \(z=0\) changes no element sum.
Substitution into \eqref{eq:second-count} therefore yields
\[
 S=\frac12\sum_{x\in F^\times}\frac{\overline{N_{P(x)}}}{x}
   =\frac c2\sum_{x\in F^\times}x^{-1}=0.
\]
The fiber containing \(x\) is nonempty, which justifies the second equality, and
inversion permutes \(F^\times\), which justifies the last.
This contradicts \eqref{eq:first-count}.
\end{proof}

\begin{remark}\label{rem:unit}
The nonzero-residue condition is essential. For \(d=1\), the polynomial
\(P\) is constant and its single nonempty fiber has cardinality \(q\),
whose image in \(F\) is zero. The proof also works when \(q=3\); the
stated range is sufficient for the application below.
\end{remark}

\section{Application to three-valued Weil sums}\label{sec:application}
We return to the power-permutation setting of \eqref{eq:weil}.
The following proposition collects the published facts used in the
argument. The labels in \eqref{eq:fibers} are the output values of \(P\).
The sources \cite{AKL,KatzDiv} use \(\psi(x^d+ux)\); setting \(u=-a\)
gives \eqref{eq:weil} and permutes the nonzero parameter set.
Theorem, equation and table locators for \cite{AKL,KatzDiv,KatzSurvey,KL}
refer to the arXiv versions specified in the bibliography.

\begin{proposition}[Katz; Katz--Langevin]\label{prop:published}
Suppose that \(d\) is a positive integer coprime to \(q-1\), where
\(q=p^n\), and that \(\mathcal W_d(F)\) is three-valued.
Then the following statements hold.
\begin{enumerate}
 \item\label{part:integral}
 The spectrum is \(\{0,A,B\}\subset\Z\), with \(AB<0\), and
 \(d\equiv1\pmod{p-1}\).
 \item\label{part:dichotomy}
 Either both \(v_p(A),v_p(B)>n/2\), or
 \(v_p(A)=v_p(B)=n/2\). In the latter case,
 \(\Delta=-AB/q\) is a positive integer not divisible by \(p\), and
 \[
  N_b\in\{0,\Delta\}\qquad(b\neq1).
 \]
 \item\label{part:special}
 The fiber over \(1\) has cardinality
 \begin{equation}\label{eq:special}
  N_1=A+B-\frac{AB}{q}.
 \end{equation}
 \item\label{part:upper}
 If \(n\) is a power of two, there exists \(a\in F^\times\) such that
 \(v_p(W_d(a))\leq n/2\).
\end{enumerate}
\end{proposition}

Part~\ref{part:integral} follows from Katz's theorems
\cite[Theorems~1.7 and~1.9]{Katz12}, restated in
\cite[Theorem~1.4]{KatzDiv} and \cite[Theorem~3.5]{KL}.
The opposite signs also follow from the first two moments.

Part~\ref{part:dichotomy} is the valuation dichotomy and its fiber
consequence \cite[Theorem~1.5 and Remark~4.6]{KatzDiv};
see also \cite[Definition~5.1 and Theorem~5.2]{KL}.
Equation~\eqref{eq:special} is \cite[Lemma~4.2]{KatzDiv}, equivalently
\cite[equation~(6)]{KL}. Part~\ref{part:upper} is the direct dyadic
bound \cite[Theorem~1.6]{KatzDiv}, whose proof uses the subfield
valuation results of Aubry, Katz and Langevin
\cite[Corollaries~4.2 and~4.4]{AKL}.

The assertion \(N_b\in\{0,\Delta\}\) in Part~\ref{part:dichotomy}
concerns integer fiber cardinalities. Katz uses the counts
\(V_u=\#\{x\in F:P(x)=u^d\}=N_{u^d}\), for \(u\neq0\).
The map \(u\mapsto u^d\)
permutes the output labels and fixes \(1\).
Moreover, \(N_0=0\): if \(P(x)=0\), then
\(x^d=(x-1)^d\), contradicting injectivity of the power map.
For odd characteristic, this equality uses that \(d\) is odd;
in characteristic two it follows directly.

When \(v_p(A)=v_p(B)=n/2\), write \(|A|=p^{n/2}A_0\) and
\(|B|=p^{n/2}B_0\), where \(p\nmid A_0B_0\). Since \(AB<0\),
we have \(\Delta=A_0B_0\). Katz's Lemma~4.4 \cite{KatzDiv} asserts
that \(A_0B_0\) times the prime-to-\(p\) part of \(|A-B|\) divides
\(N_b\) for \(b\neq0,1\). Thus \(\Delta\mid N_b\) for \(b\neq1\),
using also \(N_0=0\); see \cite[Remark~4.6]{KatzDiv}.
His Lemma~4.3 gives the moment identities, with \(V=N_1\),
\[
 \sum_{b\neq1}N_b=q-V,\qquad
 \sum_{b\neq1}N_b^2=\Delta(q-V).
\]
Thus
\[
 \sum_{b\neq1}N_b(N_b-\Delta)=0.
\]
Each summand is a nonnegative integer, since \(N_b\) is a nonnegative
multiple of \(\Delta\). Each must vanish, giving precisely the stated
\(0\)-or-\(\Delta\) conclusion. This explains why the published
reduction supplies the actual fiber pattern needed for
Lemma~\ref{lem:obstruction}.

\begin{proof}[Proof of Theorem~\ref{thm:strict}]
Write the three values as \(0,A,B\).
Proposition~\ref{prop:published}(\ref{part:integral}) ensures that they are integers.
By Proposition~\ref{prop:published}(\ref{part:dichotomy}), it is enough
to exclude \(v_p(A)=v_p(B)=n/2\). In this case \(n\) is even and at least two,
because \(A,B\) are integers. Both are divisible by \(p\), and
\eqref{eq:special} gives
\begin{equation}\label{eq:common}
 N_1=A+B+\Delta\equiv\Delta\pmod p.
\end{equation}
The fiber at \(1\) is nonempty, since it contains \(0\) and \(1\).
Every other nonempty fiber has cardinality \(\Delta\).
Consequently all nonempty fibers have the common nonzero residue
\(\Delta\bmod p\).

If \(p\) is odd, coprimality of \(d\) and the even integer \(q-1\)
makes \(d\) odd. Also \(q\geq9\), so
Lemma~\ref{lem:obstruction} contradicts this common nonzero residue.
If \(p=2\), the fixed-point-free involution \(x\mapsto1-x=1+x\)
preserves every fiber. In particular, \(N_1\) is even, whereas
\eqref{eq:common} makes it odd.
Both cases give a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:helleseth}]
Suppose that \(\mathcal W_d(F)\) is three-valued. Its nonzero values
satisfy \(v_p(A),v_p(B)>n/2\), by Theorem~\ref{thm:strict}.
Proposition~\ref{prop:published}(\ref{part:upper}) gives a nonzero
parameter at which the valuation is at most \(n/2\).
The value there must be \(A\) or \(B\), since \(v_p(0)=+\infty\).
This is a contradiction.
\end{proof}

The strict valuation bound also strengthens the quadratic-subfield
obstruction of Aubry, Katz and Langevin \cite[Theorem~1.4]{AKL}.
An exponent \(d\) is \emph{degenerate over} a finite field \(E\) of
characteristic \(p\) if \(d\equiv p^j\pmod{|E|-1}\) for some \(j\geq0\).

\begin{corollary}\label{cor:quadratic}
Let \(F=\F_{p^n}\), let \(d>0\) be coprime to \(p^n-1\), and suppose
that \(K\subset L\subseteq F\) are subfields with \([L:K]=2\).
If \(d\) is degenerate over \(K\) but not over \(L\), then
\(\mathcal W_d(F)\) is not three-valued.
\end{corollary}

\begin{proof}
Suppose that the spectrum is three-valued, so its values are integers.
Corollaries~4.2 and~4.4 of \cite{AKL} give a parameter
\(a\in F^\times\) such that
\[
 v_p(W_d(a))\leq [F:L]\,[K:\F_p]=\frac n2.
\]
This contradicts Theorem~\ref{thm:strict}.
\end{proof}

The result in \cite[Theorem~1.4]{AKL} assumes that the two nonzero
spectral values are opposites. Corollary~\ref{cor:quadratic} removes
that assumption. Its specialization \(L=F\) is the Niho case, proved
without symmetry by Charpin \cite{Charpin} for \(p=2\) and by
Helleseth, Lahtonen and Rosendahl \cite{HLR} in general; see
\cite[Theorem~10.14]{KatzSurvey} for this history and
\cite[Theorem~1.9]{AKL} for a different proof in odd characteristic.

\begin{samepage}
\section{Concluding remarks}\label{sec:closing}
The common-residue obstruction excludes the equal-half branch of the
valuation dichotomy in every degree. The power-of-two assumption enters
only through the published upper bound on a nonzero Weil value.
Three-valued power-permutation spectra are known outside the
power-of-two-degree setting \cite[Table~1]{KatzSurvey}.
The strict valuation bound applies to such spectra, while
Corollary~\ref{cor:quadratic} excludes those whose exponent changes from
degenerate to nondegenerate at a quadratic subfield step.
\end{samepage}

\section*{AI statement}
This work was developed through collaboration between the author and AI models.
GPT 6 Astra and Claude Fable 5.1 assisted with mathematical development, argument checking, and writing refinement.
The author takes full responsibility for all mathematical results and the contents of this manuscript.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} The author received no funding for this research.

\noindent\textbf{Competing interests.} The author has no competing interests to declare.

\noindent\textbf{Data availability.} The results are proved within the article
using the cited literature. No empirical datasets are used.

\end{document}